%% file: main.tex
\documentclass[10pt,twocolumn,letterpaper]{article}
\usepackage[top=0.95in,bottom=1.0in,left=0.82in,right=0.82in,columnsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage{caption}
\usepackage[hyphens]{url}
\definecolor{linkc}{rgb}{0.0,0.36,0.52}
\usepackage[colorlinks=true,linkcolor=linkc,citecolor=linkc,urlcolor=linkc,
  pdftitle={When May a Validator Release Its Share? Threshold key release on the outcome of BFT consensus},
  pdfauthor={Ember Arlynx}]{hyperref}
\input{figures/preamble}

\titleformat{\section}{\Large\bfseries}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .2ex}{0.8ex}
\setlist{nosep,leftmargin=1.6em}
\newtheoremstyle{result}{0.9ex}{0.6ex}{}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{result}
\newtheorem{res}{Result}
\newtheorem{athm}{Theorem}

\newcommand{\GF}{\mathrm{GF}}
\newcommand{\Adv}{\mathrm{Adv}}
\newcommand{\cca}{\mathrm{cca}}
\newcommand{\isa}[1]{{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}}
\newcommand{\para}[1]{\smallskip\noindent\textbf{#1}\quad}
\newcommand{\shat}{\hat{s}}
\newcommand{\RR}{\raggedright\arraybackslash}
\newcommand{\rpart}[1]{\par\smallskip\noindent\emph{#1}\ }

\begin{document}

\twocolumn[{%
\begin{center}
{\LARGE\bfseries When May a Validator Release Its Share?\par}
\vspace{0.6ex}
{\large Threshold key release on the outcome of BFT consensus\par}
\vspace{1.6ex}
{\large Ember Arlynx\par}
\vspace{0.3ex}
{\small \texttt{ember@ember.software} \quad$\cdot$\quad ORCID 0009-0002-3750-9516\par}
\vspace{0.2ex}
{\small Preprint v0.1.0 \quad$\cdot$\quad December 2026 \quad$\cdot$\quad \emph{IACR AI Policy: Predominantly AI-generated work}\par}
\vspace{0.2ex}
{\small \href{https://doi.org/10.5281/zenodo.25568603}{\texttt{doi:10.5281/zenodo.25568603}} \quad$\cdot$\quad \href{https://doi.org/10.5281/zenodo.25568602}{\texttt{doi:10.5281/zenodo.25568602}} (all versions)\par}
\end{center}
\vspace{0.6ex}
{\small\noindent\textbf{Abstract.}\quad
A BFT blockchain can hold a threshold decryption key for each future outcome and release it once that outcome is
decided. We ask when a validator may publish its key share. Attaching the share to a Tendermint precommit under a key
indexed by height and outcome is insecure for every reconstruction threshold: in a six-round execution, an adversary
controlling $f$ of $n = 3f+1$ validators and the message schedule obtains every honest validator's share for an
outcome that is never decided, although each follows the protocol. We identify two safe rules. First, a share may
accompany a Tendermint precommit if the key is bound to the height, round and block and the reconstruction threshold
is $2f+1$; because a sender encrypting before consensus cannot predict the deciding round, this rule serves per-block
decryption contexts unless paired with per-round layered keys, and $f+1$ honest precommits let the adversary
reconstruct the key before any validator decides, though no conflicting block can thereafter be decided. Second, a
validator can release after its own decision at any threshold above $f$. Both rules are machine-checked in
Isabelle/CryptHOL for models of Tendermint and of CometBFT's locking rule under adaptive corruption; for $M$ keys
drawn by an ideal dealer, post-decision security reduces to $M$ times the IND-CCA advantage of an abstract
ML-KEM-interface KEM plus $2^{-147}$.\par}
\vspace{2.5ex}
}]

\section{Introduction}\label{sec:problem}

Alice encrypts a bid for an auction that a chain settles at height 100. If the chain decides that batch $A$
closes there, everyone should be able to decrypt her bid. If it decides anything else, the bid should remain
secret. Four validators, of whom one may be corrupt, hold shares of a decryption key for the pair $(100, A)$.
We ask when a validator may publish its share.

In general a \emph{slot} is a pair $(h, a)$ of a height and an outcome, chosen by a sender in advance. The
chain decides one block at each height. Each block determines exactly one outcome, and we say that the block
\emph{realizes} that outcome. Each slot has a key pair. Anyone can encapsulate to its public key. Its
decapsulation key is shared among $n = 3f+1$ validators with reconstruction threshold $k$: any $k$ shares
reconstruct it and fewer reveal nothing. The adversary corrupts up to $f$ validators adaptively and controls
the message schedule, delaying any message for as long as it likes. Throughout, $r$ is a round, $u$, $v$ and
$w$ are blocks, and $M$ is the number of keys.

Two properties are required of a slot $(h, a)$.
\begin{itemize}
\item \emph{Secrecy.} If the chain decides at $h$ a block that does not realize $a$, the adversary never holds
  $k$ shares of the key.
\item \emph{Availability.} If it decides a block that realizes $a$, the honest validators can reconstruct the
  key without the corrupt ones. This needs $k \le n - f = 2f+1$.
\end{itemize}
The adversary holds the shares of the validators it has corrupted and every share that an honest validator
has published. Consider an execution in which the block decided at $h$ does not realize $a$. The
\emph{exposure} $e$ of the key in a state of that execution is the number of validators that have published a
share of it and are not corrupt in that state. The adversary then holds at most $f + e$ shares, so secrecy
holds if in every state of the execution
\begin{equation}\label{eq:sealed}
  f + e < k .
\end{equation}
Waiting until a block is decided ensures $e = 0$ on every undecided outcome, at the cost of an extra post-commit
message. Attaching shares to consensus votes avoids that latency, provided uncommitted rounds cannot leak enough
honest shares to violate~\eqref{eq:sealed}. Section~\ref{sec:six} shows that in Tendermint an uncommitted outcome can
accumulate a precommit from every honest validator across rounds, violating~\eqref{eq:sealed} for all $k \le n$.
Section~\ref{sec:force} derives two safe release rules—attaching shares to precommits under $(h, r, v)$ at
$k = 2f+1$, or releasing after a validator's own decision at any $k > f$—and examines their structural consequences
for pre-consensus slots and pre-decision reconstruction. Section~\ref{sec:suffice} proves safety of both rules under
adaptive corruption, Section~\ref{sec:kem} reduces slot secrecy to single-key IND-CCA security, and
Section~\ref{sec:proved} presents the machine-checked Isabelle/CryptHOL results across four consensus models.

\section{An attack on release with the precommit}\label{sec:six}

The natural rule attaches the share to the vote that commits a block. For Tendermint we use the algorithm of
Buchman, Kwon and Milosevic~\cite{buchman2018latest} and its line numbers. A height runs in rounds. In each
round a proposer sends a block $v$ with a \emph{valid round}, which is $-1$ or an earlier round. A validator holds
at most one \emph{lock}: a block, and the round in which it locked it.
\begin{itemize}
\item \emph{Prevote} (lines 22--33). On a proposal with valid round $-1$, a validator prevotes $v$ if it holds
  no lock or is locked on $v$. On one with valid round $vr \ge 0$, once round $vr$ has $2f+1$ prevotes for
  $v$, it prevotes $v$ if its locked round is at most $vr$ or it is locked on $v$. Otherwise, or on a timeout,
  it prevotes nil.
\item \emph{Precommit} (lines 36--43). A validator that has prevoted and holds the proposal and $2f+1$
  prevotes for $v$ of its round \emph{locks} $v$ at that round and precommits $v$, whatever it prevoted and
  whatever it had locked. On a timeout it precommits nil.
\item \emph{Decide} (line 49). A validator decides $v$ on $2f+1$ precommits for $v$ of one round.
\end{itemize}
Tendermint separates locking from deciding across rounds to preserve liveness under partial synchrony. If one
validator sees $2f+1$ prevotes (a \emph{polka}) for $u$ in round $r$ while timeouts hide that polka from the rest, a
permanent lock would deadlock the chain; the protocol instead allows a polka for another block $w$ in a higher round
$vr > r$ to supersede an earlier lock. Because $f$ honest locks are too few to block a later polka yet each lock
already emitted a precommit, an adversary can harvest honest precommits for $u$ round by round, at most $f$ at a time,
and still decide $w$.

\para{The natural rule.} A validator attaches its share of the slot $(h, a)$ to its precommit for a block
that realizes $a$. Release then needs no additional message, and a block is decided together with the
shares that reconstruct its key.

\begin{figure*}[t]
\centering
\input{figures/six-rounds}
\caption{Six rounds of height 100. Each cell shows a prevote and a precommit: white is $u$, grey is $w$,
dotted is nil. A bar is a lock, with the round in which it was acquired. A dot marks a precommit for $u$, to
which a share of $(100, A)$ is attached under the natural rule.}\label{fig:six}
\end{figure*}

\para{The execution.} In Alice's four-validator committee, validators 0, 1 and 2 are honest and validator 3 is
corrupt. Let $u$ be a block that realizes batch $A$ and $w$ a conflicting block that does not. Figure~\ref{fig:six}
traces six rounds of height 100. Validator 3 makes the six proposals shown and prevotes each of them, while the
adversary schedules deliveries so that only one honest validator per even round sees the polka for $u$ before its
timeout. Each validator that sees that polka locks $u$ and precommits it: validator 0 in round 0, validator 1 in
round 2, and validator 2 in round 4 (even after prevoting nil). In the odd rounds, a locked validator lawfully
prevotes $w$ as soon as the proposal's valid round is at least its locked round: validator 0, locked at round 0, does
so in rounds 3 and 5, and validator 1, locked at round 2, joins it in round 5. In round 5 both relock and precommit
$w$, validator 3 adds the third precommit, and $w$ is decided.

Every honest validator has now precommitted $u$, and the chain has decided $w$. The adversary holds all four
shares of the key of $(100, A)$ and can decrypt Alice's bid, although batch $A$ did not close.

For general $f$, replace validators 0 and 1 by groups of $f$ honest validators each, and validator 3 by the
$f$ corrupt ones. Every quorum of the execution contains at least three of the four validators of the figure, and
any three of them now stand for at least $2f+1$ validators, so every quorum remains a quorum. The adversary holds
$2f$ shares after round 0, $3f$ after round 2 and $3f+1$ after round 4. The execution does not need a corrupt
validator to make every proposal. With round-robin proposers it takes place in six consecutive rounds, whose
proposers belong to the groups of validators 0, 1, 3, 2, 0 and 1 in that order. The $f$ validators are corrupt
from the start, and the proposer of round 2 is one of them and proposes $u$ with valid round 0. The honest
proposers propose what the algorithm prescribes, and the adversary schedules deliveries and timeouts
(Result~\ref{res:six}).

The exposure is $2f+1$ and the adversary holds all $3f+1$ shares, so secrecy fails for every $k$ up to $n$:
the natural rule is insecure at every reconstruction threshold (Result~\ref{res:six}). Validators 0 and 1 precommit both $u$ and $w$, so under
the natural rule each of them publishes shares for two outcomes of one height while following the protocol. An
evidence rule that treats shares for two outcomes of one height as proof of misbehaviour would therefore slash
honest validators.

\section{Two safe release rules}\label{sec:force}

The natural rule fixes three parameters: the index of the key to which a share belongs, the vote to which the
share is attached, and the reconstruction threshold. The \emph{index} of a key is the tuple that identifies
it, and shares combine only if they belong to the same index. A decision \emph{conflicts} with a slot $(h, a)$
if it is for a block at height $h$ that does not realize $a$, and with an index $(h, r, v)$ if it is for a
block at height $h$ other than $v$.

The geometry of Tendermint quorums forces all three parameters simultaneously once shares ride on votes. Within any
single round $r$, at most $f$ honest validators can precommit a block $u$ that is later overridden: the moment $f+1$
honest validators lock $u$ at round $r$, every later quorum of $2f+1$ prevotes intersects those $f+1$ locks and can
never assemble a polka for $w \ne u$. Separating keys by round stops shares leaked across distinct rounds from
combining; restricting release to the precommit ensures every honest share carries a lock; and setting $k = 2f+1$
places reconstruction one share above the $f$ corrupt validators plus at most $f$ overridden honest locks.
Table~\ref{tab:rules} varies the three parameters on the execution of Figure~\ref{fig:six}.

\begin{table}[t]
\caption{The execution of Figure~\ref{fig:six} under four rules. ``Published with'': the event with which a
validator publishes its share. ``Shares held'': the number of shares that the
adversary holds of a key whose index conflicts with the decision. ``Thresholds'': the values of $k$ that
satisfy~\eqref{eq:sealed} in this execution and $k \le 2f+1$.}\label{tab:rules}
\centering\small
\begin{tabular}{@{}llrrl@{}}
\toprule
Published with & Key index & \multicolumn{2}{c}{Shares held} & Thresholds \\
 & & $f{=}1$ & any $f$ & \\
\midrule
precommit & $(h, a)$ & 4 & $3f+1$ & none \\
prevote & $(h, r, v)$ & 3 & $3f$ & none \\
precommit & $(h, r, v)$ & 2 & $2f$ & $k = 2f+1$ \\
own decision & $(h, a)$ & 1 & $f$ & $f < k \le 2f+1$ \\
\bottomrule
\end{tabular}
\end{table}

\para{The key index.} In the first row the shares published in rounds 0, 2 and 4 combine, because the index
$(100, A)$ does not contain the round in which a share was published. The index must therefore contain the
round and the block: $(h, r, v)$.

\para{The vote.} This is not sufficient if the share is attached to the prevote. In round 0 validators 0, 1
and 3 prevote $u$, so the adversary holds three shares of $(100, 0, u)$, and $3f$ in general, which is at
least every threshold that availability allows. A prevote places no restriction on its sender's later votes.
A precommit is sent only by a validator that has locked the block.

\para{The threshold.} With the share attached to the precommit, the adversary holds the shares of
$(100, 0, u)$ of one honest validator and of the corrupt one, and of $2f$ validators in general. So $k$ must exceed $2f$, while availability
requires $k \le 2f+1$.

\para{Release after the decision.} In the fourth row the share is not attached to a vote: a validator
publishes it only after its own decision. No validator decides $u$, and the adversary holds only the shares of
the corrupt validators.

Of the four rules of Table~\ref{tab:rules}, two are safe. In general form they are these.
\begin{itemize}
\item \emph{Vote rule} (release with a locked vote). A validator attaches its share to a vote if
  (C1)~the key is indexed by the height, the round and the block voted for;
  (C2)~the vote is a \emph{locked vote}: in any state in which more than $f$ validators that are still honest
  have cast it for an index, no decision conflicts with that index; and
  (C3)~the reconstruction threshold is exactly $2f+1$.
\item \emph{Decision rule} (release after decision). A validator publishes its share of a slot only
  after it has itself decided a block that realizes the slot's outcome. The threshold is any $k$ with
  $f < k \le 2f+1$.
\end{itemize}
The first three rows show that the vote rule fails in Tendermint when a condition is dropped. The rule
restates a construction of Xiang et al.~\cite{xiang2024latency}, who release a share for a position $r$ of a
multi-shot broadcast (on a chain, a height) and a message when a party prefinalizes the message, at the
finalization threshold. In Tendermint the position must be read as the pair of height and round
(Section~\ref{sec:related}). C2 is a state-local form of the commit inclusion condition of Boneh et
al.~\cite{boneh2025context}. Figure~\ref{fig:rules} shows, on one validator's timeline, when a share is
published under each rule.

\begin{figure}[t]
\centering
\input{figures/two-rules}
\caption{When an honest validator publishes its share (filled dot) and when the key can first be reconstructed
(open circle). (a)~The decision rule. (b)~The vote rule, under which the key can be reconstructed before any
validator has decided; from then on no block other than $v$ can be decided. Counts include the shares of the
$f$ corrupt validators, which the adversary holds without their being published.}\label{fig:rules}
\end{figure}

\para{Sender-chosen slots and early reconstruction.} Binding a vote-released key to $(h, r, v)$ carries two structural
consequences. First, a sender who encrypts to $(h, a)$ before consensus runs cannot predict which round $r^*$ will
decide height $h$; C1 therefore fails for a single pre-consensus slot key, and such slots must either follow the
decision rule—costing one post-decision message—or wrap each validator's $(h, a)$ share inside a second, per-round key
layer indexed by $(h, r)$, whose construction, proofs and sizes are given in a companion
paper~\cite{arlynx2026tske}. Without that second layer, the vote rule applies to keys whose indices the validators
fix once a block is proposed, such as the per-block decryption contexts of encrypted
mempools~\cite{boneh2025context,fernando2025trx}. Second, as Figure~\ref{fig:rules}(b) illustrates, $f+1$ honest
precommits for $(h, r, v)$ together with $f$ corrupt shares allow the adversary to reconstruct $(h, r, v)$ before any
validator has collected $2f+1$ precommits and decided $v$; condition C2 guarantees that no conflicting block $w \ne v$
can thereafter be decided, though applications requiring guaranteed finality must still wait for the commit
certificate.

\section{Security of the two rules}\label{sec:suffice}

\para{The decision rule.} Tendermint satisfies agreement: no two validators decide different blocks at one
height. Under the decision rule an honest validator publishes a share of $(h, a)$ only after it has decided a
block that realizes $a$. If the chain decides a block that does not, no honest validator ever publishes a
share of $(h, a)$. Then $e = 0$, and~\eqref{eq:sealed} holds for every $k > f$ (Result~\ref{res:a}).

\para{The vote rule.} Here shares are published before anything is decided. What is needed is condition C2
for the precommit.

\smallskip\noindent\emph{Locking.} In Tendermint, if in some state more than $f$ validators that are still
honest have precommitted $v$ in round $r$, then every block decided so far at that height is $v$.

\smallskip The argument is as follows. An honest validator precommits $v$ in round $r$ only on $2f+1$ prevotes for
$v$ in that round, and in a later round $r'$ it prevotes another block $w$ only if some round from $r$ to
$r' - 1$ had $2f+1$ prevotes for $w$. Two blocks cannot both have $2f+1$ prevotes in one round, and every set
of $2f+1$ prevotes contains one from the $f+1$ validators of the hypothesis. So the first round from $r$ on
with $2f+1$ prevotes for $w$ can be neither $r$ nor a later one. There is none, and $w$ is not decided in
round $r$ or later. An earlier decision for $w$ is excluded by the same argument with $v$ and $w$ exchanged
(Result~\ref{res:lock}).

The statement concerns one state and the validators that are still honest in it. The stronger textbook
formulation—that once $f+1$ honest validators precommit $v$, no other block is \emph{ever} decided—is false under
adaptive corruption: a validator that precommitted $v$ while honest can be corrupted afterwards and cast an
equivocating prevote that completes a polka for $w$ with unlocked validators. State-local locking suffices for the
vote rule because corruption moves that validator's share from the honest-exposure count $e$ into the corruption
budget $f$, so it is never counted twice and the adversary's total shares remain at most $2f$.

\smallskip\noindent\emph{No conflicting decision after $2f+1$ shares.} Let $S$ be a set of $2f+1$ validators each of which, in some
state, is corrupt, or has precommitted $v$ in round $r$, or has decided $v$. Then every block decided at that
height, in that state or in any later one, is $v$.

\smallskip Each of the three conditions, once true, remains true, so $S$ satisfies the hypothesis in every later state.
If a member of $S$ has decided $v$ in such a state, agreement gives the claim. Otherwise at most $f$
members are corrupt, so $f+1$ are still honest and have precommitted $v$ in round $r$, and locking applies to
that state.

This statement is proved in this form for the abstract model (Theorem~\ref{thm:later}) and in the generic
form of Result~\ref{res:b}(ii) for all three models. The argument is the confidentiality argument of Boneh et
al.~\cite{boneh2025context}, Section 7.1.2, with C2 in the place of their commit inclusion condition.

Under the vote rule, the validators whose share of $(h, r, v)$ the adversary holds form such a set as soon as
there are $2f+1$ of them. So the adversary never holds $2f+1$ shares of a key whose index conflicts with a
decision: in every state with a conflicting decision $e \le f$, and~\eqref{eq:sealed} holds at $k = 2f+1$
(Result~\ref{res:b}). In round 5 of
Figure~\ref{fig:six}, once validators 0 and 1 have precommitted $w$, the adversary holds three shares of
$(100, 5, w)$, its own included. From that state on, no block other than $w$ can be decided.

\section{Reduction to the IND-CCA security of the KEM}\label{sec:kem}

\para{Keys.} Each slot has an ML-KEM-768 key pair~\cite{nist2024fips203}, used with the standard's
encapsulation and decapsulation, unchanged. In FIPS~203, decapsulating a malformed ciphertext returns a pseudorandom
key derived from a 256-bit implicit-rejection secret $z$ that must remain indistinguishable from uniform before
release. Deriving $z$ by hashing $(ek, \shat)$ would force the reduction into the random-oracle model; instead, the
validators share two vectors over $\GF(q)$ with $q = 3329$. The first is $\shat$, the 768 coefficients of the secret
key. The second is $t$, 34 uniform field elements whose sole purpose is to fix $z$ algebraically:
\begin{equation}\label{eq:z}
  z = \Bigl(\,\sum_{i < 34} t_i\, q^{\,i}\Bigr) \bmod 2^{256} .
\end{equation}
No hash is involved, and for uniform $t$ the value $z$ lies within statistical distance $\zeta < 2^{-148}$ of
uniform. Both vectors are shared coordinate-wise by Shamir's scheme~\cite{shamir1979share} at degree $d$, so
$k = d+1$. A share is 802 field elements in 1,203 bytes, and a validator releases its share by publishing
it. An ideal functionality draws each key pair and distributes its shares; a companion
paper~\cite{arlynx2026keygen} replaces the dealer by an interactive protocol.

\para{The game.} The adversary submits consensus events one at a time: deliveries, timeouts, messages of
corrupt validators, and up to $f$ corruptions. It obtains a validator's share of a slot exactly when, in the
consensus state, the validator is corrupt or has published that share under the rule in force. It may also
obtain the whole secret of any slot but one, and the decapsulation of anything but one ciphertext. On the
excepted slot it receives one challenge, a ciphertext with either its own key or a random key, and must tell
which. For Alice the challenge slot is $(100, A)$ and the challenge key encrypts her bid.

The challenge may be issued under either of two conditions. \emph{Undecided slot}: no validator has decided
the challenge slot, and from then on the game refuses a step in which one does. \emph{Conflicting decision}: a
decision already taken conflicts with the challenge slot, and the game refuses nothing.

\para{The reduction.} It has two steps. First, by Result~\ref{res:a} the adversary never obtains more
than $d$ shares of the challenge slot. The game is therefore equal, as a distribution, to a \emph{release
game} without consensus, in which the adversary requests shares at will and a request that would give it more
than $d$ shares of the challenge slot is refused.

Second, the release game reduces to the IND-CCA game of the KEM for a single key. The reduction guesses the
challenge slot, embeds its own challenge key there, and answers requests for that slot's shares with fresh
uniform values. These answers are distributed exactly as in the game, because any $d$ shares of a degree-$d$
sharing are uniform and independent of the secret. The guess loses a factor $M$, and the reduction loses
nothing else (Result~\ref{res:release}).

In the single-key game $t$ occurs only through $z$, and replacing $z$ by a uniform value costs $\zeta$ for
each of the two challenge bits (Result~\ref{res:e2e}). For the vote rule the same steps go through at
$d = 2f$, for a challenge after a conflicting decision only (Result~\ref{res:e2eb}).

\section{Formal results}\label{sec:proved}

Results~\ref{res:six} to~\ref{res:e2eb} are machine-checked in Isabelle/HOL with
CryptHOL~\cite{basin2020crypthol}. Appendix~\ref{app:statements} states each theorem in full, with its name, the statements that this
section only summarizes, and one table of status (Table~\ref{tab:status}). In each of three models of consensus
the adversary chooses every event and corrupts adaptively, and a decision is one taken by a validator while it
was honest.
\begin{itemize}
\item The \emph{abstract model} is one height of Tendermint with $n = 3f+1$ validators. The guards of lines
  22--33, 36--43, 44--46, 49 and 57--64 are necessary conditions on the set of messages sent, and proposals
  come from the environment.
\item The \emph{line-by-line model} has one event for each \texttt{upon} rule of the algorithm, enabled
  exactly when the rule's condition holds of a process's variables and received messages. Each of its steps
  is a step of the weighted model or leaves that model's state unchanged. The layering, a log of received
  messages below the set of sent ones, follows~\cite{hvanz2026consensus}.
\item The \emph{CometBFT model} has, at the level of sent messages, the lock rule of CometBFT's branches
  \texttt{v0.34.x}, \texttt{v0.37.x}, \texttt{v0.38.x} and \texttt{main}~\cite{cometbft2026state}: a locked
  validator prevotes its locked block whatever is proposed, and drops its lock when a later round has $2f+1$ prevotes for nil or
  for another block.
\end{itemize}
The \emph{weighted model} is the abstract model for validators with voting powers (Appendix~\ref{app:models}).
It is the layer between the abstract and the line-by-line model, and the line-by-line model is simulated by it.

\begin{res}[attack on the natural rule]\label{res:six}
For every $f \ge 1$ and $3f+1$ validators of equal power there is a reachable state in which $f$ validators are
corrupt, an honest validator has decided $w$, and each of the $2f+1$ honest validators has precommitted
$u \ne w$ in some round, at most $f$ of them in any one round. This holds in the abstract model and in the weighted
model, in the CometBFT model by a variant of the execution, and in the line-by-line model with
round-robin proposers. In the line-by-line model the state is also reachable when the adversary corrupts the $f$
validators during the execution. Every entry of Table~\ref{tab:rules} for any $f$ is a count in the same
execution. Rows two and three are the counts of honest prevotes and precommits for $u$ in one round, $2f$ and $f$,
together with the $f$ corrupt validators (Theorem~\ref{thm:sixgeneral}).
\rpart{Assumes.} The models only. In the main run the $f$ validators are corrupt from the start. The timeout
guards are enforced in every model: by the strict mode in the abstract, weighted and CometBFT models
(Appendix~\ref{app:models}), and by the algorithm's own rules and timeouts in the line-by-line model.
\rpart{Does not cover.} Validator placements other than that of Theorem~\ref{thm:sixgeneral}, or proposer schedules
other than round robin.
\end{res}

\begin{res}[agreement and locking]\label{res:lock}
In every reachable state any two decisions are for the same block, and if more than $f$ validators that are
not corrupt have precommitted $v$ in round $r$, every decision is for $v$.
\rpart{Assumes.} Any of the three models. The last two have any number of validators with voting powers,
corrupt power at most $F$ and $3F$ below the total; ``more than $f$'' then reads ``power above $F$''
(Appendix~\ref{app:models}, Theorems~\ref{thm:agree} and~\ref{thm:sim}).
\rpart{Does not cover.} Liveness. The CometBFT model is transcribed from the Go source by hand and abstracts away
received-message logs, proposals and valid-block tracking. CometBFT's \texttt{v1.x} branch, which follows the
algorithm's prevote rule without an unlock step, has no separate model; that the weighted model covers it is a source
reading and is not mechanized.
\end{res}

\begin{res}[exposure]\label{res:a}\label{res:b}
(i)~\emph{Decision rule.} While no validator has decided a slot, the adversary holds at most $f$ shares of
it. Once a conflicting slot has been decided, no honest validator ever publishes a share of it.
(ii)~\emph{Vote rule.} In a state in which a decision conflicts with a key index, the adversary holds at most
$2f$ shares of that key. If it holds more than $2f$ in some state, no decision conflicts with the index in
that state or in any later one.
\rpart{Assumes.} For (i), a transition system with agreement in which an honest validator publishes a share
only after it has decided the slot. For (ii), one that also has the locking property C2, in which a share is
published only with a locked vote for its index or after its owner has decided it. The three models are
instances. Both parts are also proved with voting powers and for a product of heights with one corruption
budget (Appendix~\ref{app:rules}).
\rpart{Does not cover.} Liveness of reconstruction after a decision, or consensus protocols beyond these models (for
which Appendix~\ref{app:others} gives informal arguments without mechanized proofs).
\end{res}

\begin{res}[release game]\label{res:release}
For every adversary $\mathcal{A}$ in the release game with $M$ slots there is an explicit adversary
$\mathcal{R}(\mathcal{A})$ in the single-key IND-CCA game of the same KEM with
$\Adv^{\mathrm{rel}}(\mathcal{A}) = M \cdot \Adv^{\cca}(\mathcal{R}(\mathcal{A}))$.
\rpart{Assumes.} One key pair for each slot of a fixed list, drawn by an ideal functionality before the game.
The secret is a vector over $\GF(3329)$, shared at degree $d$ with $d < n \le 3328$. The game refuses a
corruption beyond $d$ validators and a request that would bring the challenge slot above $d$ revealed shares.
Nothing is assumed of the KEM beyond termination of its key generation. The equality holds for the signed
differences of the two games' probabilities (Theorem~\ref{thm:relfull}), and so for the advantages.
\rpart{Does not cover.} Multi-challenge adversaries, dynamic creation of slots or sharings during the game, or
concrete running-time bounds for $\mathcal{R}(\mathcal{A})$. Appendix~\ref{app:game} lists the oracle queries of both
games.
\end{res}

\begin{res}[the decision rule, end to end]\label{res:e2e}
Let $n = 3f+1 \le 3328$ validators run any of the three models while the adversary plays the game of Section~\ref{sec:kem}
under the decision rule, with one key for each of $M$ blocks, $(\shat, t)$ shared at degree $d \ge f$, and $z$
computed by~\eqref{eq:z}. For a challenge under either condition its advantage is at most
\[
  M\,\bigl(\Adv^{\cca}_{\mathrm{KG}}(\mathcal{B}) + \delta + 2\zeta\bigr)
\]
for an explicit $\mathcal{B}$. Here $\mathrm{KG}$ computes $(ek, \shat)$ from an expanded short seed and draws
$z$ uniformly, and $\delta$ is the sum of the advantages of two explicit distinguishers between the expansion
and fair bits. When the seed is the public seed together with fair bits and the expansion is the identity, each
distinguisher compares a distribution with itself, so $\delta = 0$ and the bound is
$M\,(\Adv^{\cca}_{\mathrm{KG}}(\mathcal{B}) + 2\zeta) < M\,(\Adv^{\cca}_{\mathrm{KG}}(\mathcal{B}) + 2^{-147})$, where
$\mathrm{KG}$ computes $(ek, \shat)$ from fair bits and draws $z$ uniformly. For the abstract model the bound has
the same form, with another $\mathcal{B}$, when the keys come from a modelled session of the companion protocol.
\rpart{Assumes.} The first bound: the functionality of Result~\ref{res:release}, which also gives the
adversary the squares that the companion protocol opens (the protocol obtains each key bit by opening the
square of a shared uniform nonzero value; the squares are independent of the keys), and validators of equal
power. The second: every validator follows the protocol
during key generation, while the adversary corrupts adaptively, sees a corrupted validator's state and aborts
attempts; all keys exist before consensus starts; the two phases together have at most $f$ corruptions.
\rpart{Does not cover.} The KEM is abstract: encapsulation, decapsulation and the map from randomness to keys
are arbitrary fixed functions, not linked to the standard or to its mechanized security
proof~\cite{almeida2024formally}. Nothing bounds $\delta$. A slot is a block, so an outcome that several
blocks realize is not modelled. Quantum adversaries. Appendix~\ref{app:e2ea} has the theorems and the restrictions
of the second in full.
\end{res}

\begin{res}[the vote rule, end to end]\label{res:e2eb}
Let each of $M$ key indices $(r, v)$ have a key as in Result~\ref{res:e2e}, with $(\shat, t)$ shared at
degree exactly $2f$, and let the adversary obtain a validator's share of $(r, v)$ once the validator is
corrupt or has precommitted $v$ in round $r$. For a challenge on $(r, v)$, issued after some validator has
decided a block other than $v$, the advantage is at most
$M\,(\Adv^{\cca}_{\mathrm{KG}}(\mathcal{B}) + \delta + 2\zeta)$ for an explicit $\mathcal{B}$, in each of the three
models.
\rpart{Assumes.} The functionality of Result~\ref{res:e2e}, $n = 3f+1 \le 3328$ and validators of equal power.
The $M$ indices form a list fixed before the game.
\rpart{Does not cover.} A challenge issued before a conflicting decision: the adversary can then obtain
$2f+1$ shares of the challenge index before any validator decides, unless the game refuses the steps that give
them (Section~\ref{sec:limits}). Deployments with one long-term key and a decryption context per block, as
in~\cite{boneh2025context,fernando2025trx}. Keys of sender-chosen slots. Generated keys: the companion protocol shares at degree $f$, and this rule needs $2f$. The
exclusions of Result~\ref{res:e2e} about the KEM, $\delta$ and quantum adversaries apply here too.
\end{res}

\para{Models and code.} Three conformance tests relate the models to a Rust implementation.
\begin{itemize}
\item The transition function of the abstract model, exported from Isabelle, runs alongside the nodes of a
  consensus harness at $n = 4$ and $n = 7$ under seeded schedules. Every action of a node is an event the
  model accepts, and round, step, lock and decision agree after every call. A node that refuses a step the
  model allows is not detected by the harness. One such difference is known from a separate test at the quorum
  boundary: the code under test rejects a certificate of $2f+1$ valid votes and one vote that does not belong
  to it, where the model decides.
\item On the same executions every release of a share follows the model's decision of that validator.
\item The field arithmetic, the evaluation of a sharing and the map~\eqref{eq:z} agree with the code's on the
  inputs tested.
\end{itemize}
A second consensus harness in the archive follows the algorithm rule by rule. It replays the six rounds at $n = 4$ and
$n = 7$, and at $n = 7$ under CometBFT's lock rule, and its certificates count the votes that belong and pass over the rest. No test
relates it to a model.
The other two models, the games and the model of the key-generation session are not tested against any code.
Table~\ref{tab:status} lists the tests statement by statement.

\section{Related work}\label{sec:related}

\para{Share release with a vote.} Xiang et al.~\cite{xiang2024latency} have a party reveal its share for a position of a
multi-shot broadcast and a message when it prefinalizes that message, with the secrecy and reconstruction thresholds equal to the finalization
threshold. They prove that with a gap between the two thresholds there is always an execution in which
reconstruction comes after finalization. The vote rule is their construction with the key index stated as a
condition. They list Tendermint among the protocols that fit their definition ``or can be easily adapted'' to
it, and the six-round execution shows at which granularity: a precommit fits for a height and a round, and not
for a height. They also remark that a design which reveals shares with a Tendermint
vote~\cite{bebel2022ferveo} is insecure because it assumes a single round of voting. The six-round execution
makes that remark concrete and extends it until every honest validator has published a share.

\para{Decryption contexts and commit inclusion.} Boneh et al.~\cite{boneh2025context} introduce decryption
contexts: shares of one ciphertext made under different contexts do not combine. In their framework for
leader-based atomic broadcast a party sends its share, under a context derived from a block, when it casts a
commit vote for the block or once the block is committed, at threshold $n - f$. They assume a \emph{commit
inclusion condition}: if at least $n - f - f'$ honest parties vote to commit a block, where $f'$ is the number of
parties actually corrupt, the block is eventually committed. From it they prove confidentiality by considering
the moment at which the last honest share is generated, and they explain that shares made for different blocks
must not combine. That is the argument of Section~\ref{sec:suffice} after $2f+1$ shares. C2 is a state-local
form of their condition: it is stated over the validators that are still honest in a state, and it requires
that no conflicting block be decided rather than that the block be committed. What we add is that the
precommit of Tendermint and of CometBFT's lock rule satisfies it under adaptive corruption when the block is
taken together with its round, with machine-checked proofs.\footnote{For implementers. In Tendermint a block that is proposed again in a later round keeps its
hash, since the header hash covers no round field~\cite{tendermintrs2026header}, so a context there has to
include the round. The construction of~\cite{boneh2025context} is unaffected: it derives the context from the
block's payload and ``any other necessary data''.} A decryption context plays the role of a key index, and
C1 states what it must contain.
TrX~\cite{fernando2025trx} releases shares with the final vote of AptosBFT under a context per block,
following~\cite{xiang2024latency}. These systems decrypt the ciphertexts that a block contains. A slot key
decrypts every ciphertext that was encrypted to the slot, whether or not a block includes it. It therefore
suits applications in which the outcome is the condition for decryption, and does not suit mempool privacy.

\para{Keys for future events.} Rabin and Thorpe~\cite{rabin2006timelapse} have a service generate an ElGamal
key pair for each release time by distributed key generation and publish the private key at that time.
tlock~\cite{gailly2023tlock} encrypts to any future round of a randomness beacon under one public key, by
identity-based encryption over pairings whose round keys are the beacon's threshold signatures. Slot keys follow the first approach, with an outcome of
consensus in place of a time and ML-KEM in place of ElGamal, and exist only for the slots for which keys have
been generated.
Generating them without a dealer is the subject of~\cite{arlynx2026keygen}. A second
companion~\cite{arlynx2026ceremony} has no shared key at all, and its members release under the decision rule.

\para{Finality before disclosure.} Lie and Marsh~\cite{lie2026finality} study ledger authenticators whose
honest reveal discloses a credential that, with evidence built afterwards, could authorize another action.
Finality is an abstract monotone prefix with a stated error, and consensus is not modelled. An adversary that
censors the reveal forges with the probability that such evidence is admitted, up to stated error terms
(their Theorem~3). So, where admission is otherwise public, the eligible precursors must be fixed in finalized
state before the credential is first exposed (their Corollary~2). Our question is the counterpart for secrecy, with the consensus protocol inside the model. The decision
rule is their condition with a BFT decision as the finality cut. The vote rule does not meet it, since every
share is published before any decision. It requires instead that no conflicting block can be decided once the
$(2f+1)$-th share is published, which follows from the locking property and not from a finalized fact. The
six-round execution is not an instance of their Theorem~3: nothing is rebound, and what changes after the disclosure is the block that the chain
decides.

\para{Mechanized proofs.} Fork accountability of Tendermint is proved in Ivy~\cite{galois2021tendermint}, and
agreement and termination of the algorithm of~\cite{buchman2018latest} in TLA$^+$ and
Lean~4~\cite{hvanz2026consensus}. In both, the set of faulty validators is fixed for the whole execution.
Relative to these two developments, our models add adaptive corruption,
locking over the validators still honest, CometBFT's lock rule and the composition with a cryptographic game.
Corruption during the execution is not new for mechanized Byzantine agreement in general: in the Coq model
of Algorand's consensus protocol~\cite{alturki2019algorand} the adversary can corrupt any user, each user's
state records whether it is corrupt, and asynchronous safety is proved. That model has no locking property
over the users still honest and no cryptographic game. We found no mechanized development that composes a model of a BFT
protocol with a game-based cryptographic bound. On the cryptographic side, the nearest machine-checked proofs
with adaptive corruption are EasyCrypt proofs for stake-based threshold
multisignatures~\cite{wuyunsiqin2026every}. The IND-CCA security of ML-KEM is machine-checked in
EasyCrypt~\cite{almeida2024formally}. Our bounds end at an abstract KEM and are not connected to that proof.

\para{Novelty.} To our knowledge three contributions are new: the execution in which every honest validator publishes
a share, and with it the statement that in Tendermint a key indexed without the round is insecure at every
reconstruction threshold; the form of the locking property that holds under adaptive corruption, stated in
one state over the validators still honest, which is the form of the commit inclusion condition that the
confidentiality argument of~\cite{boneh2025context} needs, together with the execution that refutes the form
quantified over all later states; and machine-checked statements of both rules, composed with a cryptographic
game. Three are new in this
setting only: adaptive corruption in a machine-checked model of Tendermint and of CometBFT's lock rule, which
the Coq model of Algorand has for another protocol; a key per outcome, which is Rabin and Thorpe's key per
release time; and the reduction of Section~\ref{sec:kem}, whose two ingredients, a guess of the challenge key
and the uniformity of $d$ Shamir shares, are standard. The vote rule, the key index as a decryption context,
the commit inclusion condition and the confidentiality argument that rests on it are
known~\cite{xiang2024latency,boneh2025context}.

\section{Limitations}\label{sec:limits}

\para{Reconstruction before a decision.} Under the vote rule, $f+1$ locked votes of honest validators and $f$
corruptions give the adversary $2f+1$ shares before any validator has decided. No conflicting block can then
be decided, but an application that requires a decision must wait for the commit certificate.

\para{Collusion.} At degree $f$ any $f+1$ validators can reconstruct the key of any slot without detection.
That is also the number at which agreement can fail. Under the vote rule the degree is $2f$, and $2f+1$
validators are needed.

\para{Availability.} Nothing here shows that a decided slot's key becomes available: $k \le 2f+1$ is necessary
and no more. Appendix~\ref{app:decoder} states what the release function returns on the shares that reach it.
No model has a clock, so none can state that they do.

\para{Scope of the formal results.} The KEM is abstract and not linked to FIPS~203, and no running time is
stated for any reduction (Results~\ref{res:release} and~\ref{res:e2e}). The seed-expansion term $\delta$ is
bounded only in the instance with fair bits, where it is $0$. Keys from the modelled key-generation protocol
are covered for the decision rule in the abstract model only, with validators that follow the protocol during
generation and all keys generated before consensus starts (Theorem~\ref{thm:composedfull}). The end-to-end
theorems cover one height, and in them a slot is a block. Under the vote rule each index of a list fixed before
the game has its own key, while the encrypted mempools that use release with a vote have one long-term key and
a context per block (Result~\ref{res:e2eb}). The CometBFT model is a reading of the source, and the conformance
tests relate only the abstract model to code, the Rust implementation in the archive
(Section~\ref{sec:proved}). Table~\ref{tab:protocols} is argued, not proved.

\para{Reproducibility and disclosure.} The companion archive contains the Isabelle theories with their session
file and the record of a build of every session, the scripts for the Tendermint and AptosBFT executions and for the numbers in the text, with their saved outputs, the two Rust consensus
harnesses with the conformance tests that relate one of them to the models, and the internal review reports. Under the IACR Policy on the Use of Artificial Intelligence Tools, this article is designated \textbf{Predominantly AI-generated work}: AI systems (Anthropic Claude, Google Gemini and OpenAI Codex) performed the bulk of the technical derivations, mechanized Isabelle/CryptHOL theories, Rust implementations, internal audits and drafting under Ember Arlynx's problem formulation, architectural direction and critique. Ember Arlynx takes full responsibility for the work's content and integrity. This preprint has not undergone external peer review or a production security audit, and the
software must not be used to protect anything of value.

{\footnotesize
\bibliographystyle{abbrvunsrt}
\bibliography{refs}
}

\appendix
\input{appendix}

\end{document}

%% file: figures/preamble.tex
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\tikzset{
  >={Stealth[length=1.7mm,width=1.3mm]},
  every picture/.style={line width=0.5pt,font=\footnotesize},
  lbl/.style={font=\scriptsize,inner sep=1pt},
  bx/.style={draw,align=center,inner sep=2.5pt,font=\scriptsize},
  grey/.style={fill=black!18},
  faint/.style={draw=black!45,text=black!55},
}

%% file: figures/six-rounds.tex
\begin{tikzpicture}[x=1cm,y=1cm]
\def\rx#1{3.75+2.2*#1}
\tikzset{
  vote/.style={draw,minimum width=5.6mm,minimum height=4.4mm,inner sep=0pt,font=\scriptsize},
  vu/.style={vote}, vw/.style={vote,fill=black!25}, vn/.style={vote,draw=black!40,densely dotted,text=black!60},
  v-/.style={vote,draw=none},
}
\def\txt#1{\csname vt#1\endcsname}
\expandafter\def\csname vtu\endcsname{$u$}\expandafter\def\csname vtw\endcsname{$w$}
\expandafter\def\csname vtn\endcsname{nil}\expandafter\def\csname vt-\endcsname{}
\def\act#1#2#3#4{%
  \node[v#3] at ({\rx{#2}-0.36},#1) {\txt{#3}};
  \node[v#4] at ({\rx{#2}+0.36},#1) {\txt{#4}};}
\def\held#1#2#3#4#5{\draw[fill=#4] ({\rx{#2}+0.36},#1-0.29) rectangle ({\rx{#3}+0.98},#1-0.62);
  \node[font=\scriptsize,anchor=west,inner sep=1.5pt] at ({\rx{#2}+0.36},#1-0.455) {#5};}
\def\shareout#1#2{\fill ({\rx{#2}+0.80},#1+0.06) circle (0.075);
  \draw ({\rx{#2}+0.64},#1+0.06) -- ({\rx{#2}+0.80},#1+0.06);}
\foreach \r/\p in {0/{(u,-1)},1/{(w,-1)},2/{(u,0)},3/{(w,1)},4/{(u,2)},5/{(w,3)}} {
  \node[font=\footnotesize\bfseries] at ({\rx{\r}},1.42) {Round \r};
  \node[font=\footnotesize] at ({\rx{\r}},1.02) {$\p$};
  \node[lbl,text=black!65] at ({\rx{\r}-0.36},0.55) {prev.};
  \node[lbl,text=black!65] at ({\rx{\r}+0.36},0.55) {prec.};
}
\foreach \r in {0,...,6} \draw[black!30] ({\rx{\r}-1.1},1.65) -- ({\rx{\r}-1.1},-5.35);
\node[anchor=west,align=left] at (0,1.02) {Proposal: value,\\[-1pt]valid round};
\foreach \y/\t in {0/{Validator 0},-1.15/{Validator 1},-2.3/{Validator 2},-3.45/{Validator 3 (corrupt)}}
  \node[anchor=west] at (0,\y) {\t};
\act{0}{0}{u}{u}\act{0}{1}{n}{n}\act{0}{2}{u}{n}\act{0}{3}{w}{n}\act{0}{4}{u}{n}\act{0}{5}{w}{w}
\act{-1.15}{0}{u}{n}\act{-1.15}{1}{w}{n}\act{-1.15}{2}{u}{u}\act{-1.15}{3}{n}{n}\act{-1.15}{4}{u}{n}\act{-1.15}{5}{w}{w}
\act{-2.3}{0}{n}{n}\act{-2.3}{1}{w}{n}\act{-2.3}{2}{n}{n}\act{-2.3}{3}{w}{n}\act{-2.3}{4}{n}{u}\act{-2.3}{5}{n}{n}
\act{-3.45}{0}{u}{-}\act{-3.45}{1}{w}{-}\act{-3.45}{2}{u}{-}\act{-3.45}{3}{w}{-}\act{-3.45}{4}{u}{-}\act{-3.45}{5}{w}{w}
\held{0}{0}{4}{white}{locked on $u$ at round 0}
\held{0}{5}{5}{black!25}{}
\held{-1.15}{2}{4}{white}{locked on $u$ at round 2}
\held{-1.15}{5}{5}{black!25}{}
\held{-2.3}{4}{5}{white}{locked on $u$ at round 4}
\node[lbl] at ({\rx{5}+0.67},-0.455) {$w$, 5};
\node[lbl] at ({\rx{5}+0.67},-1.605) {$w$, 5};
\shareout{0}{0}\shareout{-1.15}{2}\shareout{-2.3}{4}
\draw[black!30] (0,-4.0) -- ({\rx{6}-1.1},-4.0);
\node[anchor=west,align=left] at (0,-4.42) {Adversary's shares\\[-1pt]of $(100,A)$};
\foreach \r/\s in {0/2,1/2,2/3,3/3,4/4,5/4} \node at ({\rx{\r}},-4.42) {\s};
\node[anchor=west] at (0,-5.1) {Decided};
\foreach \r in {0,...,4} \node at ({\rx{\r}},-5.1) {--};
\node[draw,fill=black!25,inner sep=2.5pt] at ({\rx{5}},-5.1) {$w$};
\end{tikzpicture}

%% file: figures/two-rules.tex
\begin{tikzpicture}[x=1cm,y=1cm]
\def\xl{1.3}\def\xq{4.15}\def\xd{6.45}
\tikzset{share/.style={draw,fill=white,align=left,inner sep=2.2pt,font=\scriptsize},evt/.style={align=center,font=\scriptsize}}
\node[evt] at (\xl,1.0) {locks $v$ in round $r$,\\precommits};
\node[evt] at (\xq,1.0) {adversary holds $2f+1$\\shares of $(h,r,v)$};
\node[evt] at (\xd,1.0) {decides $v$\\itself};
\foreach \x in {\xl,\xq,\xd} \draw[black!35,densely dotted] (\x,0.6) -- (\x,-3.15);
\foreach \y/\t in {0/{(a)},-1.75/{(b)}} {
  \draw[->] (0.1,\y) -- (7.75,\y);
  \node[anchor=east,font=\footnotesize\bfseries] at (0.1,\y) {\t};
}
\fill (\xd,0) circle (0.08);
\draw[->] (\xd,0) -- (\xd,-0.42);
\node[share,anchor=north east] at (7.75,-0.42) {share of $(h,a)$};
\node[lbl,fill=white,anchor=north west,align=left] at (0.1,-0.42) {Decision rule. Slot chosen by the sender.\\Conflicting decision: at most $f$ shares held.};
\fill (\xl,-1.75) circle (0.08);
\draw[->] (\xl,-1.75) -- (\xl,-2.17);
\node[share,anchor=north west] at (0.1,-2.17) {share of $(h,r,v)$};
\node[draw,circle,inner sep=1.3pt,fill=white] at (\xq,-1.75) {};
\node[lbl,fill=white,anchor=north west,align=left] at (2.75,-2.13) {Vote rule. Reconstruction possible, at $k=2f+1$.\\Key indexed by round and block.\\Conflicting decision: at most $2f$ shares held.};
\end{tikzpicture}

%% file: appendix.tex
\section{Full statements}\label{app:statements}

This appendix states every machine-checked result in full, the ones that Section~\ref{sec:proved} only
summarizes included. A name in typewriter is the name of a theorem. The theory that contains it is named at the
head of its subsection, and the theories belong to five sessions of one Isabelle development:
\isa{Threshold\_MLKEM\_Release}, \isa{Consensus\_Coupling}, \isa{Consensus\_Models}, \isa{Release\_E2E} and
\isa{Consensus\_Models\_E2E}.
Table~\ref{tab:status}, at the end, gives the status of each statement and the test that compares its definitions
with the code.

Notation is that of the body, with these additions. $\sigma$ is a state of a transition system, $s$ a slot or
a key index, $\rho$ the public seed of a key, and $W$ the total voting power.

\subsection{Four transition systems}\label{app:models}

Each model is a function that takes a state and an event and returns the next state or refuses the event. A
state is \emph{reachable} if a sequence of accepted events leads to it from the initial state, and $\sigma'$
is \emph{later} than $\sigma$ if such a sequence leads from $\sigma$ to $\sigma'$. The adversary chooses
every event. There is no clock.

\para{State.} All models but the last have the same state. Each validator has a round, a step (propose,
prevote or precommit), a lock (a block and a round, or none) and a decision (a round and a block, or none).
The global part is the set of prevotes sent, the set of precommits sent, each vote a triple of sender, round
and a block or nil, and the set of corrupt validators. A round \emph{has a quorum} of prevotes for $x$ if the
senders of a prevote for $x$ in that round number at least $2f+1$, or, in a model with voting powers, have
power at least $W - F$. A quorum \emph{of any votes} counts the senders of the round whatever they voted for.

\para{The abstract model} (\isa{tstep}, theory \isa{Tendermint\_Model}) has $n = 3f+1$ validators. An honest
validator $p$ takes these steps.
\begin{itemize}
\item \emph{Prevote $v$ with valid round $\mathit{vr}$.} $p$ is in step propose. If $\mathit{vr}$ is none,
  $p$ holds no lock or is locked on $v$. If $\mathit{vr}$ is a round, it is below $p$'s round, it has a quorum
  of prevotes for $v$, and $p$'s locked round is at most $\mathit{vr}$ or $p$ is locked on $v$. The prevote
  is for $p$'s round, and $p$ moves to step prevote.
\item \emph{Prevote nil.} $p$ is in step propose.
\item \emph{Precommit $v$.} $p$ is in step prevote and its round has a quorum of prevotes for $v$. Then $p$
  locks $v$ at its round, sends the precommit and moves to step precommit.
\item \emph{Precommit nil.} $p$ is in step prevote.
\item \emph{Decide $v$ of round $r$.} $p$ has no decision and round $r$ has a quorum of precommits for $v$.
\item \emph{Next round.} $p$ moves to any higher round, in step propose.
\end{itemize}
A validator can be corrupted while fewer than $f$ are corrupt. A corrupt validator adds any prevote and any
precommit, for any round. A \emph{strict} mode adds the timeout guards of the algorithm: a nil precommit needs
$2f+1$ senders of prevotes of the round, and a round change goes to the next round and needs $2f+1$ senders of
precommits of the round. Every strict step is a step (\isa{strict\_step}), and reachability is taken in the
system without these guards, which has more runs. Proposals are not modelled: the environment supplies $v$
and $\mathit{vr}$. Guards read the sets of all messages sent, so receipt is not modelled either, and there is no
valid value.

\para{The weighted model} (\isa{wtstep}, theory \isa{Tendermint\_Weighted}) has the same events for $n$
validators with voting powers, total $W$, and a bound $F$ with $3F < W$. Quorums are by power, and a validator
can be corrupted while the corrupt power stays at most $F$. Outside the strict mode a precommit, for a block or
nil, may also be sent from step propose, as CometBFT does once it has seen a quorum of precommits. From a
reachable state every step of the abstract model is a step of this one at $n = 3f+1$, unit powers and $F = f$
(\isa{tstep\_is\_wtstep}, \isa{reach\_tstep\_wtstep}).

\para{The CometBFT model} (\isa{cstep}, theory \isa{CometBFT\_Model}) is weighted in the same way and has the
lock rule of \texttt{defaultDoPrevote}, \texttt{addVote} and \texttt{enterPrecommit} in
\texttt{consensus/state.go}~\cite{cometbft2026state}. An honest validator $p$ takes these steps.
\begin{itemize}
\item \emph{Prevote $v$.} $p$ is in step propose, and holds no lock or is locked on $v$. The proposal's valid
  round is not consulted.
\item \emph{Prevote nil.} $p$ is in step propose and holds no lock.
\item \emph{Unlock.} $p$ is locked at a round below $\mathit{vr}$, $\mathit{vr}$ is at most $p$'s round, and
  round $\mathit{vr}$ has a quorum of prevotes for nil or for a block other than the locked one. $p$ drops
  its lock.
\item \emph{Precommit $v$.} $p$ has not precommitted in its round, and the round has a quorum of prevotes for
  $v$. $p$ locks $v$ at its round and precommits it.
\item \emph{Precommit nil and unlock.} $p$ has not precommitted in its round, and the round has a quorum of
  prevotes for something other than $p$'s lock: for nil or another block if $p$ is locked, for a block if it
  is not. $p$ drops its lock and precommits nil.
\item \emph{Precommit nil.} $p$ has not precommitted in its round. It keeps its lock.
\end{itemize}
Decisions, round changes, corruption and the votes of corrupt validators are as in the weighted model. The
strict mode has CometBFT's guards: a nil precommit needs a quorum of any precommits of the round, or step
prevote and a quorum of any prevotes; a precommit without a prevote needs a quorum of any precommits; and a
round change is the next round after $p$ has precommitted and the round has a quorum of any precommits, or a
skip to a round that has a quorum of any prevotes or of any precommits. That every run of the Go code is a run of this model is a
reading of the code and is not mechanized.

\para{The line-by-line model} (\isa{astep}, theory \isa{Tendermint\_Alg1}) follows Algorithm~1
of~\cite{buchman2018latest} for one height, with a proposer function and a validity predicate as parameters. A
process has the variables of lines 1--9, logs of the proposals, prevotes and precommits it has received, a set
of scheduled timeouts, and a record of the rules of lines 34, 36 and 47 that have fired in a round. The
network is the set of sent proposals, prevotes and precommits. The events are the start of a process
(line~10); the delivery of one sent message to one process, at any time, in any order or never, a proposal
for round $r$ only from the proposer of $r$; one event for each \texttt{upon} rule (lines 22, 28, 34, 36, 44,
47, 49 and 55), enabled exactly when the rule's condition holds of the process's own variables and logs; the
three timeouts (lines 57, 61 and 65), at any time after they were scheduled; corruption within power $F$; and
any proposal or vote from a corrupt process. No rule or timeout of a process that has decided fires at this
height. The model is weighted.

\subsection{Agreement, locking and simulation}

\begin{athm}[agreement and locking]\label{thm:agree}
Let $\sigma$ be a reachable state of one of the four models.
(i)~If one validator has the decision $(r, v)$ and another the decision $(r', w)$, then $v = w$.
(ii)~Let $L$ be the set of validators that are not corrupt in $\sigma$ and have sent a precommit for $v$ in
round $r$. If $|L| > f$ in the abstract model, or the power of $L$ is above $F$ in the other three, then
every decision $(r', w)$ in $\sigma$ has $w = v$.
\end{athm}

\noindent The theorems are \isa{tm\_agreement} and \isa{tm\_locking} (\isa{Tendermint\_Model}), for every
$f$; \isa{wt\_agreement} and \isa{wt\_locking} (\isa{Tendermint\_Weighted}); \isa{cb\_agreement} and
\isa{cb\_locking} (\isa{CometBFT\_Model}); and \isa{alg1\_agreement} and \isa{alg1\_locking}
(\isa{Tendermint\_Alg1}), for every proposer function and validity predicate. The last three pairs hold for
every $n$, all powers and every $F$ with $3F < W$. A decision is recorded only by a step of a validator that is
honest at the time, and it stays recorded if the validator is corrupted later.

\begin{athm}[simulation; \isa{astep\_simulates}, \isa{areach\_abs}]\label{thm:sim}
Map a state of the line-by-line model to a state of the weighted model by forgetting the proposals, the valid
value and round, the logs, the timeouts and the record of fired rules. Let $\sigma$ be a state in which every
process has received only votes that were sent and a process that has not started is in round 0 and step
propose. If the line-by-line model takes $\sigma$ to $\sigma'$ by an event $e$, then either $\sigma$ and
$\sigma'$ have the same image, or the weighted model, outside its strict mode, takes the image of $\sigma$ to
the image of $\sigma'$ by the event that corresponds to $e$. Every reachable state of the line-by-line model is
such a state, and its image is reachable in the weighted model.
\end{athm}

\noindent The correspondence is this. Rules 22 and 28 become a prevote for the proposed block, or for nil
when the block is invalid or the lock forbids it. Rule 36 becomes a precommit when the process is in step
prevote and nothing otherwise, rule 44 a nil precommit, rule 49 a decision when the block is valid, and rule
55 a round change. A timeout for the current round becomes the nil vote or the round change it causes.
Corruption and the votes of corrupt processes are kept. Deliveries, the start, rules 34 and 47 and the
proposals of corrupt processes change nothing in the image. The layering, a log of received messages below
the set of sent ones, is that of the refinement of the Byzantine layer by the asynchronous layer
in~\cite{hvanz2026consensus}.

\subsection{The six-round execution}

\begin{athm}[\isa{round\_free\_binding\_exposes\_all}, \isa{cb\_round\_free\_binding\_exposes\_all}]\label{thm:sixfull}
Let $f = 1$ and let $u \ne w$ be the two blocks. The abstract model has a reachable state in which exactly one
validator is corrupt; some validator that is not corrupt has a decision $(r, w)$; every validator that is not
corrupt has sent a precommit for $u$ in some round; and so the validators that are corrupt or have sent a
precommit for $u$ in some round are all four. The CometBFT model with four validators of unit power and
$F = 1$ has a reachable state with the same properties.
\end{athm}

\noindent The states are the ends of a list of 60 events (\isa{six\_rounds}, in \isa{Tendermint\_Model}) and
of a list of 62 (\isa{csix\_rounds}, in \isa{CometBFT\_Model}). Every event is accepted in the strict mode,
which the proof establishes by rewriting with the definitions inside the logic. The first list is the
execution of Figure~\ref{fig:six}. The second differs where CometBFT's rule does: a locked validator prevotes its locked
block and not nil (validator 0 in round 1, validator 1 in round 3, validator 2 in round 5), and it prevotes
$w$ only after it has dropped its lock on the quorum of an earlier round (validator 0 in round 3 on the
prevotes of round 1, validator 1 in round 5 on those of round 3). Two corollaries follow. The locking property
is false for a key index without the round: it is not the case that, whenever more than one honest validator
has precommitted a block in some round, every decision is for that block
(\isa{round\_free\_binding\_not\_locking}). And from the final state of either run every later decision is
for $w$ (\isa{six\_w\_cannot\_lose}, \isa{csix\_w\_cannot\_lose}).

\begin{athm}[every $f$; \isa{round\_free\_binding\_exposes\_all\_general}, \isa{strict\_outcome},
\isa{cb\_round\_free\_binding\_exposes\_all\_general}, \isa{alg1\_round\_free\_binding\_exposes\_all\_general},
\isa{alg1\_adaptive\_round\_free\_binding\_exposes\_all\_general}]\label{thm:sixgeneral}
Let $f \ge 1$, let there be $3f+1$ validators of unit power with $F = f$, and let $u \ne w$ be the two blocks.
Each of the following models has a reachable state in which exactly $f$ validators are corrupt, validator 0 is not
corrupt and has the decision $(5, w)$, and every validator is corrupt or has sent a precommit for $u$ in some round.
The run that reaches it begins with the corruption of those $f$ validators, and no later event corrupts a validator.
(i)~The abstract model in its strict mode, and the weighted model in its strict mode.
(ii)~The CometBFT model in its strict mode.
(iii)~The line-by-line model with the proposer of round $r$ the validator $r \bmod (3f+1)$ and every block valid.
In the model of~(iii) the state is also reachable by a run that corrupts the $f$ validators during the execution.
\end{athm}

\noindent Theories \isa{Runs\_General} to \isa{Runs\_Results}. Validators 0, 1, 2 and 3 stand for four
\emph{seats}: two groups of $f$ honest validators, the $f$ corrupt ones, and one honest validator; the validators
from 4 on are assigned to the first three seats in turn (\isa{sizeG}). Each run is a run with four validators in which
every event of a seat is replaced by the events of its members, and the proofs show that each such replacement is a
sequence of steps of the model with $3f+1$ validators, with no assumption that one vote of power $f$ stands for $f$
votes. In~(i) and~(ii) the runs are those of Theorem~\ref{thm:sixfull} with two validators exchanged, and the $f$
corrupt validators are corrupted before any other event (\isa{strict\_runs\_general}, \isa{csix\_runs\_general}).
The run of~(i) is a run of the abstract model itself (\isa{six\_runs\_every\_f}, \isa{six\_reach\_every\_f}).
In~(iii) the four-validator run is a list of 273 events of the line-by-line model whose first event corrupts the
third seat (\isa{ssix\_length}, \isa{ssix\_many\_from\_start}, \isa{alg1\_static\_runs\_general}). The proposers of
rounds 0 to 5 are the validators 0, 1, 2, 3, 0, 1 for $f = 1$ and 0 to 5 for $f \ge 2$, which belong to the seats
0, 1, 2, 3, 0, 1 (\isa{leaders}). The proposer of round 2 is corrupt and sends $u$ with valid round 0, and each
honest proposer receives its own proposal (\isa{alg1\_static\_proposers}). In a second run, of 299 events with four
validators (\isa{asix\_length}, \isa{alg1\_adaptive\_runs\_general}), the validators of the third seat follow the
algorithm through rounds 0 and 1, one of them makes the proposal of round 2 as an honest proposer and receives it,
and they are corrupted after that. The image of the run~(iii) under the map of Theorem~\ref{thm:sim} is a run of
the weighted model outside its strict mode (\isa{alg1\_static\_projection}), and the run~(iii) has the same
prevotes and precommits as the run~(i) (\isa{alg1\_static\_agrees}). The second run has in addition the nil
precommits of rounds 0 and 1 that the validators of the third seat sent while honest (\isa{alg1\_adaptive\_agrees},
\isa{alg1\_adaptive\_projection}). Both runs have the same honest voters for $u$ as the run~(i), round by round
(\isa{alg1\_static\_counts}, \isa{alg1\_adaptive\_counts}).

The counts of honest validators in that state are theorems. Those that have precommitted $u$ in round $r$ or
earlier number $f$ for $r < 2$, $2f$ for $r < 4$ and $2f+1$ from round 4 on (\isa{six\_cumulative}). Those that
prevoted $u$ in one round number $2f$ in rounds 0, 2 and 4 and none otherwise, and those that precommitted $u$ in
one round number $f$ in rounds 0 and 2, one in round 4 and none otherwise (\isa{six\_prevotes},
\isa{six\_precommits}, \isa{six\_maxima}). With the $f$ corrupt validators these are the entries $3f$ and $2f$ of
Table~\ref{tab:rules}. Under CometBFT's rule the precommit counts are the same, and the locked validators also
prevote $u$ in rounds 1, 3 and 5, $f$, $f$ and one of them (\isa{cb\_counts}).

Every entry of Table~\ref{tab:rules} for any $f$ is a theorem for the abstract model and for the CometBFT model
(\isa{table1\_rows}, \isa{cb\_table1\_rows}). The corrupt validators together with the honest validators that
have sent the vote number $3f+1$ for the key $(h, a)$ with the precommit, at most $3f$ for a key $(h, r, u)$ with
the prevote and at most $2f$ with the precommit, both attained in round 0, and $f$ for the key $(h, a)$ with the
validator's own decision, because no honest validator has decided $u$. In the line-by-line model the first three
follow from the equal sets of honest voters above, and the fourth from \isa{alg1\_agreement}, since validator 0 has
decided $w$.

\subsection{The two release rules}\label{app:rules}

The rules are stated for any transition system, in the theory \isa{Consensus\_Coupling}. A \emph{BFT system}
(locale \isa{bft}) is a transition system with a number $f$, a set of corrupt validators in each state, for
each validator the set of slots it has decided while honest, and a relation of conflict between slots. Four
things are assumed of its reachable states. The corrupt validators are among the $n = 3f+1$ and number at most
$f$. The corrupt set only grows. Each validator's set of decided slots only grows. And \emph{agreement}: no
slot decided by one validator conflicts with a slot decided by another. A \emph{release system} adds the set
of pairs $(j, s)$ such that validator $j$, while honest, has sent its share of $s$, and assumes that it only
grows. For a slot $s$, the validators \emph{exposed} in $\sigma$ are those among the $n$ that are corrupt in
$\sigma$ or have sent their share of $s$, and the \emph{honest shares} are the validators not corrupt in
$\sigma$ that have sent it.

\begin{athm}[decision rule; \isa{undecided\_sealed}, \isa{conflicting\_decision\_seals}]\label{thm:rulea}
Assume of a release system that a validator has sent its share of $s$ only if it has decided $s$.
(i)~In a reachable state in which no validator has decided $s$, there is no honest share of $s$ and at most
$f$ validators are exposed for $s$.
(ii)~In a reachable state in which some validator has decided a slot that conflicts with $s$, and in every
later state, no validator has decided $s$, there is no honest share of $s$, and at most $f$ validators are
exposed for $s$.
\end{athm}

\noindent Part~(i) uses no property of consensus. Part~(ii) uses agreement.

\begin{athm}[vote rule; \isa{locked\_vote\_exposure}, \isa{exposed\_binding\_cannot\_lose}]\label{thm:ruleb}
Let a release system also record the pairs $(j, s)$ such that validator $j$, while honest, has cast a locked
vote for $s$, and assume two things. \emph{Locking}: in a reachable state in which more than $f$ validators
that are not corrupt have cast a locked vote for $s$, no validator has decided a slot that conflicts with
$s$. \emph{The rule}: a validator has sent its share of $s$ only if it has cast a locked vote for $s$ or has
decided $s$. Then:
(i)~in a reachable state in which some validator has decided a slot that conflicts with $s$, there are at
most $f$ honest shares of $s$ and at most $2f$ validators are exposed for $s$;
(ii)~if more than $2f$ validators are exposed for $s$ in a reachable state, then in that state and in every
later one no validator has decided a slot that conflicts with $s$.
\end{athm}

\begin{athm}[no conflicting decision after exposure, abstract model; \isa{tm\_exposed\_binding\_cannot\_lose}]\label{thm:later}
Let $\sigma$ be a reachable state of the abstract model and $S$ a set of at least $2f+1$ of its validators,
each of which, in $\sigma$, is corrupt, or has sent a precommit for $v$ in round $r$, or has a decision for
$v$. Then every decision $(r', w)$ in a state later than $\sigma$ has $w = v$.
\end{athm}

\para{Instances.} Each model is an instance of both rules. For the decision rule a slot is a block, two slots
conflict when they differ, and a validator has sent its share of a block exactly when it has decided it. For
the vote rule a slot is a pair of a round and a block, two slots conflict when their blocks differ, a
validator has decided $(r, v)$ when its decision is $(r, v)$, and the locked votes and the shares sent are
both the precommits. The lemmas are \isa{tm\_release\_after\_decision} and \isa{tm\_release\_on\_locked\_vote}
for the abstract model; \isa{cbu\_}\ldots\ and \isa{a1u\_}\ldots\ with the same endings for the CometBFT
and the line-by-line model at $n = 3f+1$ and unit powers, which are the instances that the cryptographic
theorems use; and \isa{cb\_}\ldots\ and \isa{alg1\_}\ldots\ for the same two models with voting powers.

\para{Voting powers} (theory \isa{Weighted}). The locales \isa{wbft}, \isa{wrelease\_after\_decision} and
\isa{wrelease\_on\_locked\_vote} restate the above with a number of validators, powers and a bound $F$ that
may depend on the slot, with $3F < W$ and corrupt power at most $F$. Theorems~\ref{thm:rulea}
and~\ref{thm:ruleb} hold under the same names, with the power of a set in place of its size and $F$ and $2F$
in place of $f$ and $2f$. A threshold $T$ with $2F < T \le W - F$ exists, and the validators that are not
corrupt have power at least $W - F$ (\isa{threshold\_window}, \isa{honest\_weight}). The locales of the
preceding paragraphs are the case $n = 3f+1$, unit powers and $F = f$, in both directions
(\isa{unit\_release\_after\_decision}, \isa{unit\_release\_on\_locked\_vote}).

\para{Many heights} (locale \isa{heights}, theory \isa{Weighted}). A chain is a family of release systems, one
for each height, each with its own validators, powers and bound. A state of the chain gives a state to each
height. An event specifies its height and is a step of that system alone, and it is refused if the validators corrupt at
any height would then have power above the bound of some height. Slots are pairs of a height and a slot, and
only slots of one height conflict. If every height satisfies the assumptions of the decision rule, so does
the chain, and likewise for the vote rule (locales \isa{heights\_a}, \isa{heights\_b}). So
Theorems~\ref{thm:rulea} and~\ref{thm:ruleb} hold for each slot of each height, with one corruption budget.
A step at another height adds to the validators exposed for a slot only by corrupting
(\isa{share\_of\_another\_height\_does\_not\_help}). Chains of the CometBFT model under the vote rule, and of
the line-by-line model under either rule, are instances for any validators, powers and bounds with $3F < W$
at each height (\isa{cometbft\_heights\_b}, \isa{alg1\_heights\_a}, \isa{alg1\_heights\_b}, in
\isa{Heights\_Instances}). The product allows more than a chain does: heights run concurrently, and their
validator sets are arbitrary and not derived from decided blocks.

\subsection{The release game and the protocol game}\label{app:game}

Theories \isa{Threshold\_Release}, \isa{Shamir}, \isa{GF3329} and \isa{Coupled\_Release}.

\para{The KEM} is four parameters: a distribution of key pairs $(ek, dk)$, an encapsulation that returns a
ciphertext and a key, a decapsulation that takes $ek$, $dk$ and a ciphertext, and a distribution of keys.
Nothing is assumed of them. In its single-key IND-CCA game the adversary receives $ek$, may decapsulate any
ciphertext but the challenge, and asks once for a challenge, which is a fresh ciphertext with its own key or
with a key from the key distribution. $\Adv^{\cca}$ is the absolute difference of the probabilities that it
outputs true in the two cases.

\para{The release game} has $n$ validators, a degree $d$, a list of $M$ distinct slots and a sharing
algorithm for $dk$. A functionality draws a key pair for each slot and shares its $dk$. The adversary's
queries are these.
\begin{itemize}
\item The encapsulation key of a slot.
\item \emph{Corrupt $j$.} Refused if more than $d$ validators would be corrupt, or if the challenge slot
  would have more than $d$ shares revealed. Afterwards the adversary obtains $j$'s share of any slot.
\item \emph{Vote $(j, s)$.} Validator $j$'s share of $s$ is published. Refused if the challenge slot would
  have more than $d$ shares revealed.
\item \emph{Release $s$.} The whole $dk$ of any slot other than the challenge slot.
\item \emph{Decapsulate} under the key of any slot, except the challenge ciphertext under the challenge
  slot.
\item \emph{Challenge $s$}, once, on a slot that has not been released and has at most $d$ shares revealed.
\end{itemize}
The shares \emph{revealed} for $s$ are those of the corrupt validators and those published for $s$.

\begin{athm}[\isa{release\_exact}, \isa{release\_secure}, \isa{gf3329\_release\_secure}]\label{thm:relfull}
Assume that key generation and sharing terminate, that the set of share values is finite, that the list of
slots is nonempty and its slots are distinct, and that the shares of any $d$ validators are uniform and
independent, whatever $dk$ is. Then for every adversary $\mathcal{A}$ and the explicit adversary
$\mathcal{R}(\mathcal{A})$,
\begin{multline*}
 \Pr[\mathrm{Rel}_1(\mathcal{A})] - \Pr[\mathrm{Rel}_0(\mathcal{A})] \\
  = M\,\bigl(\Pr[\mathrm{CCA}_1(\mathcal{R}(\mathcal{A}))] - \Pr[\mathrm{CCA}_0(\mathcal{R}(\mathcal{A}))]\bigr),
\end{multline*}
where a subscript is the challenge bit and each event is that the game outputs true. The assumption holds
when $dk$ is a vector over $\GF(3329)$ indexed by a finite set, shared coordinate by coordinate by Shamir's
scheme at degree $d$ at the points $1, \dots, n$, with $d < n \le 3328$.
\end{athm}

\noindent The uniformity of Shamir shares is \isa{shamir\_shares\_uniform} (theory \isa{Shamir}): for distinct
nonzero points, $d$ below their number, and any $d$ or fewer positions, the shares at those positions are
uniform and independent for every secret. The reduction never holds the secret of the slot it guesses. That
its uniform answers are distributed exactly as in the game for an adaptive adversary is proved by conditioning
the sharing on the shares obtained so far.

\para{The protocol game} replaces the queries \emph{corrupt} and \emph{vote} by a transition system
(locale \isa{coupled\_release}). The adversary submits events, which the game executes when the system accepts
them, and obtains validator $j$'s share of $s$ exactly when, in the current state, $j$ is corrupt or has sent
its share of $s$. The other queries are unchanged, and no query counts revealed shares. A predicate says when a slot
is \emph{fresh} in a state. The challenge is allowed on a fresh slot only, and four things are assumed: the
corrupt set and the set of sent shares only grow, at most $d$ of the $n$ validators are corrupt, and in a
reachable state at most $d$ validators are exposed for a fresh slot. The game has a \emph{checked} form, which
refuses an event that would make the challenge slot no longer fresh.

\begin{athm}[\isa{prot\_game\_is\_release\_game}, \isa{unchecked\_game}]\label{thm:protfull}
(i)~For each challenge bit, the checked protocol game with an adversary $\mathcal{A}$ has the same output
distribution as the release game with an explicit wrapper around $\mathcal{A}$, which runs the transition
system itself and turns each share it obtains into a query \emph{corrupt} or \emph{vote}.
(ii)~If a fresh slot stays fresh under every step, the unchecked game has the same output distribution as the
checked one.
\end{athm}

\noindent With Theorem~\ref{thm:relfull} the advantage in the protocol game is at most $M$ times the IND-CCA
advantage of an explicit adversary against the same KEM (\isa{coupled\_secure},
\isa{coupled\_secure\_unchecked}). The two conditions for the challenge in Section~\ref{sec:kem} are two
choices of the predicate, at $n = 3f+1$.
\begin{itemize}
\item \emph{Undecided slot.} A slot is fresh when no validator has decided it. The game is checked. The
  exposure assumption is Theorem~\ref{thm:rulea}(i) and needs $f \le d$. Theorem
  \isa{sealed\_while\_undecided} of the locale \isa{release\_after\_decision\_mlkem}.
\item \emph{Conflicting decision.} A slot is fresh when some validator has decided a slot that conflicts
  with it, which is stable, so the game is unchecked. The exposure assumption is
  Theorem~\ref{thm:rulea}(ii) with $f \le d$, or Theorem~\ref{thm:ruleb}(i) with $d = 2f$. Theorems
  \isa{sealed\_once\_decided\_otherwise} of \isa{release\_after\_decision\_mlkem} and of
  \isa{release\_on\_locked\_vote\_mlkem}.
\end{itemize}
These three theorems hold for any system that satisfies the rule's locale and any KEM whose $dk$ is a vector
over $\GF(3329)$, with the advantage of that same KEM on the right.

\subsection{The decision rule, end to end}\label{app:e2ea}

Theories \isa{Shared\_Z}, \isa{Coupled\_Shared\_Z}, \isa{Composed\_Keygen}, \isa{Composed\_Shared\_Z},
\isa{Composed\_Seeded\_Z} and \isa{Composed\_Dealt}, with \isa{MLKEM\_Keygen} and \isa{KEM\_Steps}.

\begin{athm}[the value $z$; \isa{z\_of\_uniform}, \isa{z\_eps\_34}]\label{thm:zfull}
Let $t$ be uniform in $\GF(3329)^k$, $N = 3329^k$, $b = N \bmod 2^{256}$ and
$z(t) = (\sum_{i<k} t_i\,3329^{\,i}) \bmod 2^{256}$. For every distinguisher $D$, the probabilities that $D$
outputs true on $z(t)$ and on a uniform integer below $2^{256}$ differ by at most
\[
  \zeta_k = \frac{b\,(2^{256} - b)}{N \cdot 2^{256}}, \qquad\text{and}\qquad \zeta_{34} < 2^{-148} .
\]
\end{athm}

\noindent $D$ is any function into distributions on a bit, with no bound on its cost. The body writes $\zeta$
for $\zeta_{34}$.

\para{Three steps.} The first is in the single-key game. Let the secret of a KEM be $(\shat, t)$, with decapsulation using
$z = G(t)$ for a fixed function $G$. Its IND-CCA advantage is at most that of the KEM whose $z$ is drawn from
a given distribution and kept in the key, plus the advantages of two explicit distinguishers between $G(t)$
and that distribution (\isa{shared\_z\_step}). For $G = z(\cdot)$ and the uniform distribution each of these is
at most $\zeta_k$ (\isa{int\_z\_cca}). Second, the advantage for keys computed from a public seed $\rho$ and
fair bits is at most the advantage for keys computed from $(\rho, \text{bits})$ expanded from a short seed,
plus the advantages of two explicit distinguishers between the expansion and $(\rho, \text{fair bits})$
(\isa{uz\_seeded}). This holds for every seed distribution and every expansion function, and no
pseudorandomness is assumed: it appears as those two terms, which the body calls $\delta$. Third, the
companion protocol obtains each bit from a shared uniform nonzero $x$ by opening $x^2$. The squares are
uniform nonzero squares and independent of the keys (\isa{mpc\_pool\_exact}), so an adversary that is given
every square before its first query gains nothing (\isa{mpc\_release\_secure}). There are no squares for $t$.

\para{The ideal key generation} of Theorem~\ref{thm:idealfull} draws $\rho$ from a given distribution and a
given number of fair bits for each slot, computes $(ek, \shat)$ from them by a fixed function, draws $t$
uniform in $\GF(3329)^k$ and shares $(\shat, t)$ at degree $d$ at the points $1, \dots, n$. The function
stands for the matrix expansion, the transform and the encodings of the standard, and is arbitrary in the
theorems.

\begin{athm}[ideal key generation; \isa{tendermint\_sealed\_while\_undecided\_int\_z},
\isa{tendermint\_sealed\_once\_decided\_otherwise\_int\_z}]\label{thm:idealfull}
Let $f \le d < 3f+1 \le 3328$, and let each of $M$ distinct blocks have a key from the ideal key generation.
Let the adversary receive every opened square and then play the protocol game on the abstract model, where it
obtains a validator's share of the key of $v$ exactly when the validator is corrupt or has decided $v$, and
decapsulation uses $z(t)$. Then, for a challenge on a block that no validator has decided, with the game
checked, and also for a challenge on a block such that some validator has decided a different one, with the
game unchecked, its advantage is at most
\[
  M\,\bigl(\Adv^{\cca}_{\mathrm{KG}}(\mathcal{B}) + \delta_1 + \delta_0 + 2\zeta_k\bigr) .
\]
Here $\mathcal{B}$ is explicit, $\mathrm{KG}$ computes $(ek, \shat)$ from an expanded short seed and draws
$z$ uniformly below $2^{256}$, and $\delta_b$ is the advantage of an explicit distinguisher between the
expansion and $(\rho, \text{fair bits})$. The bound holds for every seed distribution and expansion function.
\end{athm}

\noindent For the seed distribution $(\rho, \text{fair bits})$ and the identity as expansion, each
distinguisher compares a distribution with itself, so $\delta_1 = \delta_0 = 0$ (\isa{dist\_adv\_same}) and the
bound is $M\,(\Adv^{\cca}_{\mathrm{KG}}(\mathcal{B}) + 2\zeta_k)$ with $\mathrm{KG}$ drawing fair bits and a
uniform $z$. The same instance applies to Theorem~\ref{thm:modelsfull}. It is not stated as a separate theorem.

\begin{athm}[generated keys; \isa{core\_tendermint\_is\_ideal}, \isa{core\_r\_indep},
\isa{core\_tendermint\_int\_z\_while\_undecided},
\isa{core\_tendermint\_int\_z\_once\_decided\_otherwise};
\isa{core\_tendermint\_int\_z\_seeded\_while\_undecided},
\isa{core\_tendermint\_int\_z\_seeded\_once\_decided\_otherwise};
\isa{dealt\_tendermint\_int\_z\_while\_undecided},
\isa{dealt\_tendermint\_int\_z\_once\_decided\_otherwise}]\label{thm:composedfull}
Let $f \le d < 3f+1 \le 3328$. In a first phase the validators generate one key for each of $M$ blocks by the
modelled session of the companion protocol, against a strategy that, as a function of what it has seen,
corrupts validators one at a time, receives the state of each corrupted validator as it is before the opening,
and aborts attempts of a session before their opening, at most a fixed number per key. Every validator follows
the protocol. All sessions then open their outputs, and each validator erases everything but its share of $(\shat, t)$. In
a second phase the adversary plays the protocol game on these keys, on the abstract model started in the state
in which the validators corrupted so far are corrupt, under the decision rule, with decapsulation using
$z(t)$.
(i)~With the game checked, this two-phase game has the output distribution of the release game with the ideal
key generation, run by an explicit simulator.
(ii)~In that ideal key generation $t$ is uniform and independent of $(ek, \shat)$.
(iii)~For a challenge under either condition the advantage is at most
\[
  M\,\bigl(\Adv^{\cca}_{\mathrm{KG}^{\circ}}(\mathcal{B}') + 2\zeta_k\bigr),
\]
where $\mathcal{B}'$ is explicit and $\mathrm{KG}^{\circ}$ computes $(ek, \shat)$ by the session's key map
from a public seed and fair bits and draws $z$ uniformly below $2^{256}$. It is also at most the bound of
Theorem~\ref{thm:idealfull} for the session's key map, with $\mathcal{B}'$ in place of $\mathcal{B}$.
(iv)~The first bound of~(iii) also holds, for another explicit $\mathcal{B}'$, when the validators deal the randomness of each attempt: each deals one
sharing per chunk, the candidates for the bits and the sharing of $t$ are rows extracted from the dealt sharings, and the state of a
corrupted validator includes its own sharings and the share it received from every dealer.
\end{athm}

\noindent Part~(i) holds for any session and any transition system that meet the assumptions of the two
games (\isa{composed\_is\_ideal}). The session's key map is
$ek = \mathrm{enc}(\rho,\, A_\rho \shat + \hat{e})$, where $\shat$ and $\hat{e}$ are linear images of the
bits, $A_\rho$ is linear and $\mathrm{enc}$ is an encoding from which $\rho$ and its second argument can be
read back. The restrictions of Theorem~\ref{thm:composedfull} are these.
\begin{itemize}
\item \emph{The KEM is abstract.} Encapsulation, decapsulation and the key maps are arbitrary fixed functions,
  in the session up to linearity. The checked instances use a toy KEM with $t$ of 34 elements, which shows that
  the assumptions can be met without forcing any advantage to zero. Nothing links the right-hand sides to
  FIPS~203.
\item \emph{A passive first phase.} The adversary corrupts, observes and aborts during key generation, and
  sends no wrong message.
\item \emph{Two phases in order.} Every session opens its output before the first consensus event. Keys generated while
  earlier slots are released, and refreshed sharings, are not covered.
\item \emph{One budget.} If the strategy corrupts more than $f$ validators in the first phase, which is
  possible only for $d > f$, the game ends with no output. At $d = f$, the degree the protocol produces, this
  cannot happen (\isa{tm\_start\_total}).
\item \emph{The session is a model.} A corrupted validator's state is what the model of the companion
  paper~\cite{arlynx2026keygen} puts in it, and each opening is one step after erasure. In parts~(i) to~(iii) every squared value is
  uniform and nonzero and the sharing of $t$ is one uniform sharing. In part~(iv) both follow from the dealing, and
  the blinds and masks of the session's checks are still drawn as uniform sharings.
\item \emph{Scope.} The decision rule, one height, the abstract model at $n = 3f+1$ and unit powers, a slot
  being a block, a fixed list of blocks and one challenge. No running time is stated for $\mathcal{B}$
  or $\mathcal{B}'$.
\end{itemize}

\subsection{Both rules in the three models}\label{app:e2eb}

Theory \isa{Int\_Z\_Models}, over \isa{Coupled\_Shared\_Z} and the theories of the three models.

\begin{athm}[both rules, ideal key generation]\label{thm:modelsfull}
Let $3f+1 \le 3328$, let the keys come from the ideal key generation of Section~\ref{app:e2ea}, and let the adversary
receive every opened square and then play the protocol game, in which decapsulation uses $z(t)$. In each of the following
cases its advantage is at most
$M\,(\Adv^{\cca}_{\mathrm{KG}}(\mathcal{B}) + \delta_1 + \delta_0 + 2\zeta_k)$ for an explicit $\mathcal{B}$, with the
notation of Theorem~\ref{thm:idealfull}.
\begin{itemize}
\item \emph{Vote rule.} A key for each of $M$ key indices $(r, v)$ of a fixed list, $(\shat, t)$ shared at degree
  exactly $2f$, a share that the adversary obtains once its validator is corrupt or has precommitted $v$ in round $r$, a
  challenge on an index $(r, v)$ such that some validator has decided a block other than $v$, and the unchecked game. The
  abstract model (\isa{tendermint\_locked\_vote\_sealed\_once\_decided\_otherwise\_int\_z}), the CometBFT model
  (\isa{cometbft\_locked\_vote\_sealed\_once\_decided\_otherwise\_int\_z}) and the line-by-line model
  (\isa{alg1\_locked\_vote\_sealed\_once\_decided\_otherwise\_int\_z}).
\item \emph{Decision rule}, at a degree $d$ with $f \le d < 3f+1$, a key for each of $M$ blocks, and a challenge under either condition. The
  CometBFT model (\isa{cometbft\_sealed\_while\_undecided\_int\_z},
  \isa{cometbft\_sealed\_once\_decided\_otherwise\_int\_z}) and the line-by-line model
  (\isa{alg1\_sealed\_while\_undecided\_int\_z}, \isa{alg1\_sealed\_once\_decided\_otherwise\_int\_z}). The abstract
  model is Theorem~\ref{thm:idealfull}.
\end{itemize}
The CometBFT and the line-by-line model are taken at $n = 3f+1$ and unit powers, the latter for every proposer function
and validity predicate.
\end{athm}

\noindent Each case is an instance of one theorem per rule that holds for any transition system satisfying the
assumptions of Theorem~\ref{thm:rulea} or~\ref{thm:ruleb} (\isa{sealed\_while\_undecided\_int\_z},
\isa{sealed\_once\_decided\_otherwise\_int\_z}, \isa{locked\_vote\_sealed\_once\_decided\_otherwise\_int\_z}). Under the vote rule the
adversary may obtain every share that was attached to a precommit, those sent before any decision included, and no
enabled step is refused. No form with the challenge before a conflicting decision is stated. In a game that refuses
only decisions of the challenge index, the adversary obtains $2f+1$ shares of an undecided index from $f+1$ honest
precommits and its own $f$, and so the key. The list of key indices is fixed before the game, and rounds beyond it
have no keys. Keys from the modelled session are treated for
the decision rule in the abstract model only (Theorem~\ref{thm:composedfull}).

\subsection{The release function}\label{app:decoder}

\begin{table*}[t]
\caption{Status of every statement. ``Checked'' is machine-checked in Isabelle/HOL, with CryptHOL for the
games. The last column gives what compares the
statement's definitions with the Rust code, by running the definition exported from Isabelle beside the code
on the same inputs; ``none'' means that nothing does.}\label{tab:status}
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\RR}p{4.3cm}>{\RR}p{2.2cm}>{\RR}p{3.5cm}>{\RR}X@{}}
\toprule
Statement & Body & Status & Conformance test \\
\midrule
Six-round execution, $f = 1$ (Theorem~\ref{thm:sixfull}) & Result~\ref{res:six} & checked, both lock rules &
  the consensus harness runs the six-round schedule under the strict guards alongside the abstract model \\
Six-round execution, every $f$, with the counts behind Table~\ref{tab:rules}
  (Theorem~\ref{thm:sixgeneral}) & Result~\ref{res:six} &
  checked, abstract model and CometBFT's lock rule, corruption from the start & none \\
Six-round execution in the line-by-line model with round-robin proposers, every $f$
  (Theorem~\ref{thm:sixgeneral}) & Result~\ref{res:six} &
  checked, corruption from the start; a second theorem with corruption during the execution & none \\
\addlinespace
Agreement and locking (Theorem~\ref{thm:agree}) & Result~\ref{res:lock} & checked, four models &
  abstract model: its transition function alongside the nodes of the harness, $n = 4$ and $7$, seeded schedules
  with late and duplicate deliveries, timeouts and an equivocating corrupt validator; the other three: none \\
Simulation (Theorem~\ref{thm:sim}) & Result~\ref{res:lock} & checked & none \\
The CometBFT model describes the Go code & Result~\ref{res:lock} & neither: a reading of the source & none \\
\addlinespace
Decision rule and vote rule (Theorems~\ref{thm:rulea}, \ref{thm:ruleb}), with powers and heights &
  Result~\ref{res:a} & checked &
  decision rule: on the harness executions every release follows the model's decision of that validator; the
  rest are assumptions of a locale \\
No conflicting decision after exposure (Theorem~\ref{thm:later}) & Section~\ref{sec:suffice} & checked, abstract model & none \\
\addlinespace
Release game (Theorem~\ref{thm:relfull}) & Result~\ref{res:release} & checked &
  field arithmetic, evaluation points and the evaluation of a sharing; the games are not executable \\
Protocol game (Theorem~\ref{thm:protfull}) & Section~\ref{sec:kem} & checked & none \\
\addlinespace
The value $z$ (Theorem~\ref{thm:zfull}) & Result~\ref{res:e2e} & checked & the map from $t$ to $z$ \\
Decision rule, ideal keys (Theorem~\ref{thm:idealfull}) & Result~\ref{res:e2e} & checked &
  the ideal key distribution against the output of an honest session of the key-generation code (4 validators
  and one key; 7 and two keys) \\
Decision rule, generated keys (Theorem~\ref{thm:composedfull}) & Result~\ref{res:e2e} & checked &
  the model of the session: none \\
\addlinespace
Both rules in the three models, ideal keys (Theorem~\ref{thm:modelsfull}) & Results~\ref{res:e2e},
  \ref{res:e2eb} & checked & the key distribution, as above; the vote rule: none \\
\addlinespace
Release function (Theorem~\ref{thm:decoderfull}) & Section~\ref{sec:limits} & checked; assumes the
  Berlekamp--Massey theorem for~(iii) and the parity-check property &
  the function with its errors at the share width of 802 elements, $n = 4$ and $7$; the row decoder's output
  on inputs around the decoding radius; the key-validity predicate has no model \\
\bottomrule
\end{tabularx}
\end{table*}

Theories \isa{Release\_Decoder} and \isa{Availability}. The theorems so far state when a key remains secret.
This subsection concerns the function that reconstructs it, as the implementation has it for shares that hold
one field element per coordinate of $(\shat, t)$. The model (\isa{release\_unpacked}) has the function's
control flow. A \emph{submission} is a validator's index and a vector. The function
\begin{enumerate}
\item refuses fewer than $2f+1$ submissions, then a submission whose index is out of range, then a repeated
  index;
\item decodes all coordinates jointly at degree $f$, which gives a polynomial for each coordinate and a set
  of \emph{rejected} submissions. A fast path interpolates each coordinate through the first $f+1$ submissions
  that an error locator has not marked. It accepts if every submission off the interpolants is marked and
  $f + 1$ plus twice their number is at most the number of submissions, and these submissions are then the
  rejected ones. Otherwise a slow path decodes coordinate by coordinate with a row decoder, and the rejected
  submissions are all the positions it lists;
\item refuses if no decoding is found, or if a key-validity predicate fails of the decoded vector;
\item refuses unless at least $2f+1$ submissions are not rejected;
\item returns the decoded vector, the validators of the rejected submissions, and the number of the others.
\end{enumerate}
The set that the locator marks is a parameter, and the statements hold for every such set, because the
function never trusts it. The key-validity predicate is a parameter as well.

\begin{table*}[t]
\caption{Release with a vote in other protocols, by key index and vote. $k$ is the reconstruction threshold.
``Secure?'' concerns secrecy, paired with the upper bound on $k$ imposed by availability (that honest stake alone
reaches $k$). In Jolteon and HotStuff-2 ($< 1/3$ Byzantine stake), availability requires $k \le 2/3$ of stake
($2f+1$ at unit weights). In Alpenglow v1.2, Assumption~1 ($< 20\%$ Byzantine, $> 80\%$ correct stake) allows
$k \le 80\%$, while its $20\%{+}20\%$ Assumption~2 ($< 20\%$ Byzantine and $\le 20\%$ crashed, $> 60\%$ correct stake)
caps $k$ at $60\%$. Every row is argued or replayed, and none is proved.}\label{tab:protocols}
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\RR}p{2.5cm}>{\RR}p{2.3cm}>{\RR}p{1.8cm}>{\RR}p{2.6cm}>{\RR}X>{\RR}p{1.9cm}@{}}
\toprule
Protocol & Share bound to & Sent with & Secure? & Reason & Basis \\
\midrule
AptosBFT: Jolteon~\cite{gelashvili2022jolteon} with order votes & epoch, round, digest & order vote &
  yes, at $k = 2/3$ of stake ($2f+1$) &
  $f+1$ honest order voters force every later certified block to extend this one, matching the $2/3$ availability cap & argued; a replay attains
  exposure $f$ \\
 & outcome or digest, no round & order vote & no, up to $k = 3f$ &
  two blocks with one outcome collect $2f$ honest order votes and a third block is ordered & replayed \\
 & any & first vote & no & a certificate that the adversary withholds is abandoned after a timeout & argued \\
\addlinespace
HotStuff-2~\cite{malkhi2023hotstuff2} & view, block & second-phase vote & yes, at $k = 2f+1$ &
  the protocol's own locking lemma, matching the $2f+1$ availability cap & argued \\
\addlinespace
Alpenglow v1.2~\cite{kniep2026alpenglow} & slot & notarization vote &
  no at $k = 60\%$; yes at $k = 80\%$ (Assump.~1) &
  a skip certificate can override a notarization at 60\%; at 80\% fast finalization excludes it, though extra crashes under Assump.~2 lose availability & argued \\
 & slot & finalization vote & yes, at $k = 60\%$ of stake (Assump.~2) &
  under its 20\% Byzantine bound, $> 40\%$ correct finalization voters exclude a skip certificate, meeting the 60\% availability cap of Assump.~2 & argued \\
\bottomrule
\end{tabularx}
\end{table*}

\begin{athm}[\isa{release\_unpacked\_sound}, \isa{no\_release\_below\_quorum},
\isa{release\_unpacked\_available}]\label{thm:decoderfull}
Let the validators hold a Shamir sharing of degree $f$ of a vector $s$ at distinct points. Call a submission
\emph{correct} if it is its validator's share.
(i)~If at most $f$ of the submissions are not correct and the function returns a vector, then the vector is
$s$, the count it returns is at least $2f+1$, and at least that many submissions are correct.
(ii)~If at most $f$ of the submissions are not correct and fewer than $2f+1$ are correct, the function returns
an error.
(iii)~If the submissions have distinct indices in range and number at most $3f+1$, at least $2f+1$ of them are
correct, and the key-validity predicate holds of $s$, then the function returns $s$, exactly the validators
whose submissions are not correct, and the number of correct submissions.
\end{athm}

\noindent Parts~(i) and~(ii) assume of the row decoder only what the code tests before it returns a result:
the polynomial has degree at most $f$, the positions it lists are few enough, and every position off the
polynomial is listed. The row decoder as coded meets this with any function in place of its error locator
(\isa{row\_decode\_checked}), on one specification: its test that all syndromes vanish is modelled as the
statement that the row is a codeword, and the parity-check property behind that is not proved. Part~(iii)
also assumes that the row decoder is correct: a position it lists is an error, and a row within the decoding
radius is decoded. For the code's decoder this is the Berlekamp--Massey theorem, which is assumed and not
formalized (locales \isa{row\_decoder}, \isa{locator}).

The quorum of $2f+1$ in step~4 is needed because of $t$. A reconstructed $\shat$ can be checked against $ek$,
and no public value determines $t$. Given $f$ honest submissions, $f$ corrupt validators can place their own
submissions on a polynomial through them with a $t$ of their choice. So the function differs from a decoder
that returns the unique nearby codeword: on a set of fewer than $2f+1$ submissions in which the honest shares
exceed the corrupt values by more than $d$, that decoder returns the key and the function returns nothing
(\isa{below\_quorum\_the\_decoders\_differ}).

In the abstract model the statement becomes conditional availability
(\isa{tendermint\_key\_released}). Let $d = f$ and let the keys come from the ideal key generation. In a
reachable state in which every validator that is not corrupt has decided $v$, on any set of submissions that
contains the share of each such validator and arbitrary submissions of the corrupt validators, the function with a correct row
decoder returns the key of $v$, provided the key-validity predicate holds of it. No lemma exhibits such a
state, and the statement is not proved for keys from the modelled session.

\subsection{Status}

Table~\ref{tab:status} lists every statement. One difference between a model and the code under test is known. The
model decides on any set of precommits that contains a quorum. The code refuses a certificate that holds
$2f+1$ valid votes and one more that does not belong, such as a vote of another round or a repeated
validator. The code is the narrower side, so no safety statement is affected. In the other direction the
tests check one case, the nil prevote on a valid proposal, so a node that refuses a step the model allows
would go unseen.

\section{Other protocols}\label{app:others}

Table~\ref{tab:protocols} applies the vote rule to votes of protocols other than Tendermint. Nothing in it is
proved. A row marked \emph{argued} is an argument on paper from the cited specification or source. A row
marked \emph{replayed} rests on a script that replays the vote rules of the public source and asserts each
guard. The rows that say ``yes'' are to be read as conjectures. They are argued for static corruption, and
whether they hold under adaptive corruption in the form of Section~\ref{sec:suffice} is open.

\para{The round in the key index.} The second row shows why the round matters outside Tendermint. Two blocks
in different rounds can contain the same batch of ciphertexts. If the index omitted the round, the shares
attached to order votes for the two blocks would combine, giving $2f$ honest shares, while a third block is
ordered. Alpenglow is the one protocol in the table in which a sender can specify the decision unit in
advance, because its slots follow a clock.

\para{Deployed systems.} TrX binds its shares to a context per block, and the accompanying proposal requires
that shares cannot be combined across rounds~\cite{aptos2026aip144}, which is condition C1. As read on
21~December 2026, the public source of the deployed system broadcasts a share only after the block is ordered,
and the on-chain configuration has a secrecy threshold of one half and a reconstruction threshold of two
thirds~\cite{aptos2026core}. Under those thresholds release on the order vote would fail C3, and release
after ordering is the decision rule.

\para{The decision rule in CometBFT.} A share of a sender-chosen slot $(h, a)$ can be sent in the vote extension
of height $h+1$, where the application may reject a precommit whose extension does not
verify~\cite{cometbft2026abci}. Release then has the liveness of the chain, one block late, and relies on
agreement only. This path is argued and not tested against a chain.
FairyRing~\cite{fairblock2026fairyring} sends shares of keys indexed by height in vote extensions; its timing
is not analysed here.